\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit}
\usepackage{hyperref}

\definecolor{lfmblue}{HTML}{214761}
\definecolor{lfmteal}{HTML}{2D6F73}
\definecolor{lfmgreen}{HTML}{477A55}
\definecolor{lfmgray}{HTML}{626B73}
\definecolor{lfmlight}{HTML}{EDF3F5}

\hypersetup{
  colorlinks=true,
  linkcolor=lfmblue,
  citecolor=lfmteal,
  urlcolor=lfmteal,
  pdftitle={Machine-Checked Weak-Field Clock Sourcing from a Directed C19 Lattice Action},
  pdfauthor={Greg D. Partin}
}

\setlist{itemsep=0.25em,topsep=0.5em}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Nnineteen}{\mathcal{N}_{19}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\code}[1]{\texttt{#1}}

\title{\bfseries Machine-Checked Weak-Field Clock Sourcing\\
from a Directed C19 Lattice Action\\[0.45em]
\large A Lean 4 Stage-2 derivation toward an Einstein limit,\\
with scoped vacuum Maxwell and free Dirac sectors}
\author{Greg D. Partin\\
\small LFM Research, Los Angeles, California, USA\\
\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{December 27, 2026 \quad Version 1.1}

\begin{document}
\maketitle

\begin{abstract}
We present a Lean 4 formalization of a static weak-source result for a local,
two-field action on a directed C19 cubic stencil. Each lattice site
carries complex three-component fields $\Psi_i,\chi_i\in\C^3$. The action
contains a sixth-power radial well, an antisymmetric $\chi\wedge\Psi$ area
coupling, and a direct C19 $\chi$ spring. Lean verifies the finite-lattice
variation, the reciprocal centered equations, and an explicitly prepared
rotating populated family that solves those equations.

On that family, the derivative of the native two-layer energy is proportional
to the C19 Laplacian of the fractional $\chi$-magnitude deficit. A lattice
Green-function theorem, uniqueness, and fixed-physical-scale mesh refinement
then give, in the weak (distributional) sense,
\[
  \Delta\Phi=\frac{\rho_E}{12D},\qquad
  d(y)=\int\frac{\dd E(x)}{4\pi(12D)\lVert y-x\rVert},\qquad \Phi=-d,
\]
for the declared clock readout and the measured first-order excess energy.
The result includes bounded extended sources, every observation point of a
uniform solid ball, and the inverse-distance far field. From the same action,
separate hypotheses yield a source-free circular Maxwell branch and a bridge
to the previously formalized free Dirac sector; both have continuum speed
$\sqrt{12}$ in the chosen lattice units.

Version 1.1 extends the weak-source clock sector to a uniform positively
weighted spherical shell and a separately evolved central point source of
exactly the same measured first-order excess energy. For the prepared V3.7
family, every interior detector converges to the same nonzero clock deficit;
exterior detectors agree with the equal-energy point preparation. Cone-volume
weights yield the classical spherical shell integral; the native source-to-clock
handoff and a uniform finite-spacing error away from the surface are machine
checked. The negative derivative of the limiting potential is zero in the
cavity and inverse-square outside, not a theorem of material acceleration.

The formal result is deliberately narrower than a derivation of Einstein's
field equations. The background amplitude is prepared initial data, the
population is chosen to satisfy the native Euler row, and identifying
$\lVert\chi\rVert/19$ with a physical clock still requires an independent
operational argument. Spatial geometry, momentum and stress closure, generic
source formation, radiative gravity, observational calibration, and the full
Einstein equation remain open. The contribution is therefore a
machine-checked weak-field source-and-continuum theorem for a specified
lattice family, not a claim of general-relativistic closure.
\end{abstract}


\section{Purpose and claim boundary}

The long-term program is to test whether familiar continuum laws can be read
from a local discrete substrate without placing those laws into the update
rule. Einstein's field equation is the eventual gravitational target,
\begin{equation}
  G_{\mu\nu}+\Lambda g_{\mu\nu}=8\pi G\,T_{\mu\nu},
  \label{eq:einstein-target}
\end{equation}
but it is not a theorem of the present release. The completed formal chain
stops earlier: it derives one static, first-order energy-source law for a
declared clock observable on a prepared family, and proves the corresponding
three-dimensional Green-function and continuum statements. Version 1.1
preserves the original Stage-2 content~\cite{Paper121v1} and adds the
spherical-shell clock result accepted in LeanPool PR 1674~\cite{LeanPool1674}.
The original joint light and matter sectors remain historical statements
under their original hypotheses. Einstein's original theory~\cite{Einstein1916} provides the target context; it is not used
as an axiom in the Lean development.

This distinction is essential. The proof establishes more than a numerical
fit: the lattice equations, energy accounting, source relation, discrete
uniqueness, and continuum limits are machine checked. It establishes less
than general relativity: no spacetime metric or Einstein tensor is inserted
or reconstructed in the released stages. The status ladder is shown in
Fig.~\ref{fig:stages}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  node distance=5mm,
  done/.style={draw=lfmgreen,fill=lfmgreen!12,rounded corners,text width=0.86\linewidth,inner sep=7pt,align=left},
  open/.style={draw=lfmgray,fill=black!3,rounded corners,text width=0.86\linewidth,inner sep=7pt,align=left},
  arrow/.style={-{Latex[length=2.3mm]},thick,draw=lfmgray}
]
\node[done] (s1) {\textbf{Stage 1 -- released:} vary the action; prove reciprocal centered equations and admissible native histories.};
\node[done,below=of s1] (s2) {\textbf{Stage 2 -- released:} weak clock-source and Green limits, shell extension; scoped vacuum Maxwell and free Dirac sectors.};
\node[open,below=of s2] (s3) {\textbf{Stage 3 -- open:} reconstruct spatial geometry from wave-built clocks, rulers, and signals on the same histories.};
\node[open,below=of s3] (s4) {\textbf{Stage 4 -- open:} derive the remaining leading momentum and stress observables.};
\node[open,below=of s4] (s5) {\textbf{Stage 5 -- open:} assemble and test the sourced static weak-field Einstein equation.};
\draw[arrow] (s1)--(s2);
\draw[arrow] (s2)--(s3);
\draw[arrow] (s3)--(s4);
\draw[arrow] (s4)--(s5);
\end{tikzpicture}
\caption{Release boundary of the LeanEinsteinDerivation program. Green boxes
are in the public Stage-2 release; gray boxes are not claimed here.}
\label{fig:stages}
\end{figure}

\section{Native fields, geometry, and action}
\label{sec:action}

Each site $i$ of a reciprocal cubic lattice carries
\begin{equation}
  \Psi_i,\chi_i\in\C^3,
  \qquad \chi_0=19,
  \qquad B=1,
  \qquad \kappa=19.
\end{equation}
The C19 neighborhood has six face neighbors of weight $2$ and twelve edge
neighbors of weight $1$. The action sums all 18 directed incidences, so each
undirected physical bond occurs in both orientations. The number 19 labels
one center, six face directions, and twelve edge directions; it is not an SI
calibration.

Define the densities and antisymmetric product
\begin{equation}
  \rho_{\Psi,i}=\Psi_i^\dagger\Psi_i,
  \qquad
  \rho_{\chi,i}=\chi_i^\dagger\chi_i,
  \qquad
  W_i=\chi_i\wedge\Psi_i.
\end{equation}
In the Lean source, $\wedge$ is stored as the three independent components of
the antisymmetric product. With $L=T-U$,
\begin{align}
T={}&\frac12\sum_i\lVert\dot\Psi_i\rVert^2
     +\frac12\sum_i\lVert\dot\chi_i\rVert^2,\\
U_{\mathrm{local}}={}&\sum_i\left[
  \frac{(\rho_{\chi,i}-\chi_0^2)^6}{4\chi_0^8}
  +\frac12\rho_{\chi,i}\rho_{\Psi,i}
  +\frac14\rho_{\Psi,i}^2\right],\\
U_{\mathrm{area}}={}&\sum_i\sum_{n\in\Nnineteen}
  \frac{w_n}{2\chi_0^2}\lVert W_{i+n}-W_i\rVert^2,\\
U_{\chi\mathrm{-spring}}={}&\sum_i\sum_{n\in\Nnineteen}
  \frac{w_n}{2}\lVert\chi_{i+n}-\chi_i\rVert^2,\\
U={}&U_{\mathrm{local}}+U_{\mathrm{area}}+U_{\chi\mathrm{-spring}}.
\label{eq:action}
\end{align}
This is the V3.7 action in the formal repository and the algebraic action
documented as the Paper 45 v40.5 area-plus-spring framework~\cite{PartinPaper45}.
It differs from the earlier v40.3 action by its sixth-power density well and
its direct $\chi$ spring. Results proved for either action are not silently
transferred to the other.

Let
\begin{equation}
  S_i=\rho_{\Psi,i}+\rho_{\chi,i},\qquad
  G_i=\sum_{n\in\Nnineteen}w_n(W_i-W_{i+n}),\qquad
  H_i=\sum_{n\in\Nnineteen}w_n(\chi_i-\chi_{i+n}).
\end{equation}
Real-coordinate variation of the real and imaginary field components gives
\begin{align}
\ddot\Psi_i={}&-S_i\Psi_i-\frac{2}{\chi_0^2}
  (G_i\mathbin{\times}\chi_i^*),
\label{eq:gov1}\\
\ddot\chi_i={}&-\left[\rho_{\Psi,i}
  +\frac{3(\rho_{\chi,i}-\chi_0^2)^5}{\chi_0^8}\right]\chi_i
  -\frac{2}{\chi_0^2}(\Psi_i^*\mathbin{\times}G_i)-2H_i.
\label{eq:gov2}
\end{align}
The bond-force factors of two follow from directed double enumeration. A
centered update reads one committed layer and writes both next fields
synchronously:
\begin{equation}
  q_i^{m+1}=2q_i^m-q_i^{m-1}+(\Delta t)^2a_i(q^m),
  \qquad q=(\Psi,\chi).
\end{equation}
No metric register, Poisson solver, external force, held source, or third
evolution equation appears in this native action.

\section{Formal architecture}

The development separates three logical layers:
\begin{enumerate}
  \item \textbf{Substrate layer.} The action, C19 incidence structure,
  finite variations, and centered recurrence are expressed directly in Lean.
  \item \textbf{Operational layer.} A family of exact histories is selected,
  and the scalar readout $\lVert\chi\rVert/19$ is declared as the clock
  observable for this stage. Native two-layer energy is read from the same
  fields and action.
  \item \textbf{Continuum layer.} Source strength is differentiated on each
  mesh, physical geometry is held fixed, and the mesh spacing tends to zero.
  A continuum potential is then inferred from the convergent readouts.
\end{enumerate}
The direction is substrate $\to$ readout $\to$ continuum law. The continuum
Poisson equation is not used as the lattice update.

Stage 1 proves, on every finite reciprocal C19 lattice and every nonzero time
step, that stationarity under all independent complex $\Psi$ and $\chi$
variations is equivalent to both centered equations. It also checks the
incoming and outgoing copies of every directed bond. On the infinite cubic
lattice, the local energy expression used in Stage 2 is identified with the
finite action's kinetic-plus-potential allocation.

\section{Prepared rotating family and declared clock}
\label{sec:family}

The weak-source theorem is not a statement about every solution of
Eqs.~\eqref{eq:gov1} and \eqref{eq:gov2}. It uses a prepared rotating populated family. Let
\begin{equation}
  A=\frac{7565233}{500000}=15.130466,
  \qquad
  w(y)=\frac{3(y-19^2)^5}{19^8},
  \qquad
  m=w'(A^2)=\frac{15(A^2-19^2)^4}{19^8}.
\end{equation}
The amplitude $A$ is initial-state data. It was selected during a finite
redshift comparison and is not derived from the action. Define
\begin{equation}
  p_0=\frac{mA^2-w(A^2)}{\tfrac32(1-m)},
  \qquad K=p_0+w(A^2),
  \qquad D=A^2+\frac32p_0.
\label{eq:background}
\end{equation}
Lean proves positivity of the relevant quantities and the cancellation
identity
\begin{equation}
  mD=K+\frac12p_0.
\label{eq:cancellation}
\end{equation}

For a bounded lattice profile $u_i$ and sufficiently small source parameter
$s$, set
\begin{equation}
  r_s(i)=A-su_i,
  \qquad
  p_s(i)=K-w(r_s(i)^2)+\frac{12s(\mathcal{L}_{19}u)_i}{r_s(i)},
\label{eq:prepared-family}
\end{equation}
where $\mathcal{L}_{19}$ is the positive normalized C19 operator. The
population formula is not an independent force law: it is the unique
site-by-site value that makes the radial Euler row vanish on this ansatz.
Lean proves an open interval around $s=0$ on which radii, populations, and
centered phase rates remain positive and the complete histories freely obey
the released recurrence at every committed layer.

The Stage-2 clock is the declared magnitude readout
\begin{equation}
  C_s(i)=\frac{r_s(i)}{19},
  \qquad d_s(i)=\frac{A-r_s(i)}{A}=\frac{s u_i}{A}.
\label{eq:clock}
\end{equation}
Lean separately proves that the $\chi$ phase advances by a common multiplier
throughout this family. What remains unproved is that a freely running
inhabitant clock made from the same waves must read $C_s$. Accordingly, the
paper calls $C_s$ the \emph{declared clock readout}, not proper time.

\section{Native energy and the weak source identity}

For adjacent time layers $q^m,q^{m+1}$, the local energy allocates both kinetic
terms, the onsite term, and all outgoing directed bonds. Summing it on a
finite lattice exactly recovers $T+U$. Energy conservation for arbitrary
discrete histories is a separate question; the theorem here uses the exact
allocation identity.

On the rotating family, differentiating the complete local energy at $s=0$
gives
\begin{equation}
  E_{1,i}:=\left.\frac{\partial E_i(s)}{\partial s}\right|_{s=0}
  =\frac{12D}{A}(\mathcal{L}_{19}u)_i.
\label{eq:source-identity}
\end{equation}
The direct $\chi$-spring energy starts at second order about the homogeneous
reference, while the onsite and kinetic contributions combine through
Eq.~\eqref{eq:cancellation}. The exterior-area term vanishes on the aligned
family. This yields the first-order source law
\begin{equation}
  \mathcal{L}_{19}d_1=\frac{E_1}{12D},
  \qquad d_1=\left.\frac{\partial d_s}{\partial s}\right|_{s=0}.
\label{eq:lattice-poisson}
\end{equation}

The construction in Eq.~\eqref{eq:prepared-family} is an existence result: a
population is prepared so that the selected profile is an exact solution.
To remove the concern that a Green profile alone creates the conclusion, the
formalization proves a converse. Any bounded, decaying tangent in the
admitted family whose measured first-order energy has finite support is
uniquely determined by that measured source and its value at infinity. The
proof uses a C19 maximum principle to show that a decaying homogeneous
remainder vanishes. This strengthens the source relation within the family,
but it still does not show that generic compact matter dynamically relaxes
into the family.

\section{Green function, mesh scaling, and continuum limit}
\label{sec:continuum}

Let $a>0$ be the lattice spacing. A fixed physical source is represented by
lattice strength $s/a$; multiplication by $a$ converts the derivative of
native site energy into cell energy, and division by $a^3$ gives energy
density. The exact mesh identity is
\begin{equation}
  \frac{\mathcal{L}_{19}d_a(i)}{a^2}
  =\frac{\rho_{E,a}(i)}{12D}.
\label{eq:mesh-poisson}
\end{equation}
Thus refinement does not merely add cubes to a changing problem. The source
geometry, observation point, and physical source measure are fixed while
$a\to0$.

The formal chain proves the fundamental-solution row, symmetry, positivity,
inverse-distance bound, and decay of the C19 Green kernel. For bounded
extended sources it proves weak convergence of cell energies and clock
curvatures against bounded continuous test functions. An independent smooth
test establishes that the scaled C19 stencil converges to minus the trace of
the ordinary Hessian. Combining the sign convention
$\mathcal{L}_{19}\to-\Delta$ with $\Phi=-d$ gives, in the weak/distributional
sense formalized by the preceding test-function theorem,
\begin{equation}
  \Delta\Phi=\frac{\rho_E}{12D}.
\label{eq:continuum-poisson}
\end{equation}
Here $\rho_E$ denotes the energy-source measure, or its density when one
exists. For a finite positive energy measure $E$,
\begin{equation}
  d(y)=\int_{\R^3}\frac{\dd E(x)}{4\pi(12D)\lVert y-x\rVert},
  \qquad
  \lim_{\lVert y\rVert\to\infty}\lVert y\rVert d(y)
  =\frac{E(\R^3)}{4\pi(12D)}.
\label{eq:green-continuum}
\end{equation}
These are the numerical equations that emerge in the released chain. Their
coupling is fixed in native units by the prepared background through $D$.
No identification with Newton's $G$ or SI units is made.

For a uniform solid ball of any positive radius, Lean discharges the
integrability and convergence hypotheses at every observation point,
including the center, surface, and exterior. The interior profile depends on
the energy distribution; only the far coefficient depends solely on total
energy. This is a weak-source derivative on each mesh followed by a mesh
limit, not a finite-strength nonlinear Schwarzschild theorem.

\section{A uniform shell and a matched point preparation}
\label{sec:shell}

The classical Newton shell theorem states that the potential inside a
uniform hollow spherical shell is constant, and its exterior field is
that of a central point mass~\cite{TatumShell}. Its continuum integral is
not new mathematics. The new question here is whether the \emph{native}
weak-source clock readout of the prepared C19 family has that behavior,
with the shell and point profiles obtained independently and compared by
their measured first-order excess energy rather than by prescribing equal
clock fields. The extension accepted in LeanPool PR
1674~\cite{LeanPool1674} addresses exactly that question.

\subsection{Fix the geometry and match measured energy}

Let $R>0$ be fixed and $S^2\subset\R^3$ the unit sphere. The Lean construction
uses the rotation-invariant measure $\sigma$ on $S^2$ derived from Euclidean
cone volume, with $\sigma(S^2)=4\pi$. Push it forward along
$X_R(u)=Ru$ for $u\in S^2$. For the point comparator, use the same total
measure $\sigma(S^2)$ assigned to the origin, independent of detector.
The shell weights are uniform; the pushforward has fixed total measure
rather than a change in total load with $R^2$.

At every positive lattice spacing $a$, each source is assigned by the
physical cell containing its position. The two Green profiles and their
populations are prepared independently using Eq.~\eqref{eq:prepared-family}.
At a fixed mesh the native histories use strength $s/a$ and freely obey
the centered V3.7 update at sufficiently small $s$ around zero. The
material population remains positive and both histories approach the same
declared clock at spatial infinity, $A/19$.

Write $\mathcal E$ for the measured first-order excess energy obtained
by differentiation at $s=0$, with the mesh scaling of section 6.
The theorem \texttt{matched\_measured\_mass} equates summed measured
derivatives for the two preparations at every mesh and readout epoch:
\begin{equation}
 M:=\mathcal E_{\rm shell}(\R^3)
  =\mathcal E_{\rm point}(\R^3)
  =\frac{12D}{A}\,\sigma(S^2)>0.
 \label{eq:shellmass}
\end{equation}
Here $A,D$ are the fixed reference coefficients defined earlier.
This is a positive \emph{measured excess-energy derivative}, not a
calibration to a material mass in kilograms. The native evolution
theorem \texttt{shell\_and\_point\_free} retains the open-neighborhood
qualification on source strength at each mesh.

\subsection{Evaluate the spherical kernel}

Set $r=\lVert y\rVert$ for a fixed detector $y$ off the shell,
and $C_M=M/[4\pi(12D)]$. The native continuum handoff represents the
shell clock-deficit tangent by the reciprocal-distance Green kernel.
The measure construction proves, rather than presupposes, the uniform
angular weights. Its height coordinate $u_1$ has distribution $2\pi$
times Lebesgue measure restricted to $[-1,1]$. Rotational invariance of
the measure reduces the integral at any detector to an axial one:
\begin{align}
 I_R(y)&=\int_{S^2}\frac{\dd\sigma(u)}{\lVert y-Ru\rVert}\nonumber\\
 &=2\pi\int_{-1}^1
    \frac{\dd v}{\sqrt{r^2+R^2-2rRv}}
   =\frac{4\pi}{\max(r,R)},\qquad r\ne R .
 \label{eq:shellkernel}
\end{align}
The center $r=0$ is included. The angular integral and cone-volume
measure are verified in Lean, with $R>0$ and the detector separated
from the shell. The surface itself is outside the theorem.

For any positive sequence $a_n\to0$ of mesh spacings and any fixed
readout epoch $t$, denote the fractional clock-deficit derivatives in
the containing cell of a detector by $d_{R,n}(y)$ and $d_{P,n}(y)$
for the shell and point source, respectively. The theorem
\texttt{clock\_limit} gives
\begin{equation}
 \lim_{n\to\infty} d_{R,n}(y)=
 \frac{C_M}{\max(r,R)}
 =\begin{cases} C_M/R,&0\le r<R,\\ C_M/r,&r>R.\end{cases}
 \label{eq:shellclock}
\end{equation}
In the normalization of Eq.~\eqref{eq:shellmass}, $C_M=1/A$.
The point preparation independently has limit $C_M/r$ at all
nonzero radii. Therefore the cavity deficit is nonzero relative to the
remote reference, although the \emph{difference} between any two cavity
clock tangents vanishes:
\begin{align}
 \lim_{n\to\infty}\{d_{R,n}(x)-d_{R,n}(y)\}&=0,
 &&\lVert x\rVert,\lVert y\rVert<R,\nonumber\\
 \lim_{n\to\infty}\{d_{R,n}(y)-d_{P,n}(y)\}&=0,
 &&\lVert y\rVert>R .
 \label{eq:shellcomparison}
\end{align}
These universally quantified detector comparisons form the theorem
\texttt{newton\_shell} in the namespace\par\noindent\texttt{LeanEinstein.Stage2.NewtonShell}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.6cm,y=2.25cm]
 \fill[lfmlight] (0,0) rectangle (1,1.06);
 \draw[->] (0,0) -- (3.25,0) node[right] {$r/R$};
 \draw[->] (0,0) -- (0,1.2) node[above] {$d/(C_M/R)$};
 \draw[densely dashed,lfmgray] (1,0)--(1,1.08)
   node[above,black,font=\small] {shell surface};
 \draw[very thick,lfmteal] (0,1)--(0.985,1);
 \draw[very thick,lfmblue,domain=1.015:3.12,samples=100]
   plot (\x,{1/\x});
 \draw[fill=white,lfmteal] (1,1) circle [radius=1.5pt];
 \foreach \x in {1,2,3} \draw (\x,.018)--(\x,-.018) node[below] {\x};
 \draw (.04,1)--(-.04,1) node[left] {1};
 \node[font=\small,lfmteal] at (.48,.83) {cavity};
 \node[font=\small,lfmblue] at (2.03,.66) {exterior $1/r$};
\end{tikzpicture}
\caption{Normalized limiting fractional clock deficit from Eq.~\eqref{eq:shellclock}.
The open circle marks the excluded shell surface, not a proof of a jump.
This is a schematic of the theorem, not measured data.}
\label{fig:shellclock}
\end{figure}

\subsection{Uniform control and direct readout checks}

Given any positive margin $\delta$ from the shell and tolerance
$\varepsilon>0$, \texttt{uniform\_shell\_clock} supplies a positive
mesh threshold $a_*$ so that every $0<a<a_*$, every readout epoch and
every detector with $|r-R|\ge\delta$ obeys
\begin{equation}
 \left|d_{R,a}(y)-\frac{C_M}{\max(r,R)}\right|
 \le\varepsilon\,\sigma(S^2).
 \label{eq:shelluniform}
\end{equation}
This controls two cavity tangents within twice the bound when both
stay at least $\delta$ from the wall. The cone-volume weighting,
separation, lattice Green kernel refinement and cell rounding are
accounted for by the uniform-error theorems; no approximate
cancellation of only a few lattice cells substitutes for the limit.

The explicit unit-radius witness uses $a_n=(n+1)^{-1}$. Two off-center
detectors $(1/2,0,0)$ and $(-1/5,3/10,0)$ each agree in the limit with the
center. Exterior detectors $(0,2,0)$ and $(1,2,2)$ have radii $2$ and
$3$; each agrees with the separately evolved point source at its own
location and the limiting deficits have ratio $3:2$.

With the original sign convention $\Phi=-d$, Eq.~\eqref{eq:shellclock}
implies
\begin{equation}
 -\frac{\dd\Phi}{\dd r}=
 \begin{cases}
 0,&r<R,\\ -C_M/r^2,&r>R .
 \end{cases}
 \label{eq:shellfield}
\end{equation}
The theorem \texttt{radial\_field} establishes the negative radial
derivative of a limiting potential, not the measured acceleration of a
test body. Neither finite-strength shell formation, general moving
sources, operational proper time, calibrated Newton's constant, material
free fall, general relativity nor empirical agreement has been proved.
The order of limits remains differentiation at zero strength on each mesh,
then fixed-geometry refinement. The shell result adds a native
measured-energy comparison and controlled clock limit to the earlier
source law, not an extra governing equation.

\section{Scoped light and matter sectors from the same action}

The original Version 1.0 public Stage-2 theorem packages three sectors
because they share the same native action, not because one common
microscopic state simultaneously realizes all three. These historical
light and matter statements remain under their original hypotheses; the
new shell proof belongs to the relocated owner clock-sector project.

\subsection{Vacuum Maxwell branch}

A four-face circular ``corkscrew'' launch with $\Psi=0$ and nonzero $\chi$
solves the native update on a selected axis and transverse internal frame.
The exact lattice dispersion has a long-wave group speed $\sqrt{12}$. In the
continuum limit, the measured fields satisfy
\begin{equation}
  \partial_t B=-\nabla\times E,
  \qquad
  \partial_t E=12\,\nabla\times B,
  \qquad
  \nabla\cdot E=\nabla\cdot B=0.
\end{equation}
This is a source-free solution for either handedness along the selected axis,
consistent with Maxwell's vacuum equations~\cite{Maxwell1865}. It does not
derive charged sources, a universal internal-to-spatial frame map, or the
general sourced Maxwell system.

\subsection{Free Dirac branch}

The formalization proves equality of the complete local action with a pinned
revision of LeanDiracDerivation before taking its quadratic limit. It then
imports the free transverse Dirac certificate, including the C19 spatial
symbol and its finite-spacing remainder. The matter and light speeds agree
at $\sqrt{12}$ in the declared lattice units. A positive-frequency uniform
rest example has phase-space density $4$ and zero current in that
normalization, matching a free Dirac rest mode~\cite{Dirac1928}. It is not a
localized electron, a charge derivation, transport, or interacting QED.

\section{Machine-checked statement and reproducibility}
\label{sec:repro}

The original Version 1.0 Stage-2 source is pinned to LeanEinsteinDerivation commit
\href{https://github.com/gpartin/LeanEinsteinDerivation/tree/e30a7ca6ec72e5f1f3bb55879993af4def112fe8}{\code{e30a7ca}}~\cite{LeanEinsteinRepo}.
The build uses Lean \code{v4.35.0-rc2}, Mathlib revision
\code{06535612}, and LeanDiracDerivation revision
\code{b9a928a}. The accompanying reproducibility manifest records every full
revision. The commands are
\begin{verbatim}
lake build
lake env lean tools/Stage1Audit.lean
lake env lean tools/Stage2Audit.lean
\end{verbatim}
The audit scripts collect axioms for the release theorems and reject anything
outside Lean's standard allowlist \code{propext},
\code{Classical.choice}, and \code{Quot.sound}. The source contains no
\code{sorry} or \code{admit}. LeanPool merged the Stage-2 joint theorem into
its main branch in pull request 1194~\cite{LeanPool1194}. That merge is
evidence of independent proof integration and build compatibility; it is not
physics peer review. These are the historical commands and pins, not the
current owner package's toolchain.

The clock and Green results were subsequently relocated under
LeanGravityDerivation in LeanPool PR 1396~\cite{LeanPool1396}.
The new Version 1.1 shell extension is accepted in LeanPool PR
1674 (merge \code{64bba6d})~\cite{LeanPool1674}. The owner source pin for
this manuscript is
\href{https://github.com/gpartin/LeanGravityDerivation/tree/74b436532a45665b8e94b6b01970c58dbea0e308}{\code{74b4365}}~\cite{GravityOwner}.
That revision reproduces all nine accepted NewtonShell implementation
modules, translating the package import names and five downstream
module-visibility headers to match the existing legacy owner package.
No theorem statement or proof body is altered. The earlier proofs
remain in the owner package. For the current owner snapshot use Git, elan
and Python 3.10+:
\begin{verbatim}
git clone https://github.com/gpartin/LeanGravityDerivation.git
cd LeanGravityDerivation
git checkout --detach 74b436532a45665b8e94b6b01970c58dbea0e308
lake exe cache get
python verify.py
\end{verbatim}
Lean 4.36.0 is pinned, with dependency C19Core
\href{https://github.com/gpartin/C19Core/tree/08d4e14fc0b26857a08f631224cb58794a5abeae}{\code{08d4e14}}
and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{\code{fc4f59e}}.
The exact full dependency revisions are in the owner lockfile. The
compiled-declaration verifier builds every owner module and checks coverage
and axiom dependencies; its allowed axioms remain \code{propext},
\code{Classical.choice}, and \code{Quot.sound}. The original joint
theorem still belongs to its historical project; importing the owner
gravity package does not silently import the separate historical
Maxwell and Dirac sectors.

\subsection*{Principal release witnesses}

\begin{description}[style=nextline,leftmargin=0pt,labelindent=0pt,labelsep=0pt,labelwidth=0pt,font=\normalfont\ttfamily]
  \item[Stage1.equations\_of\_motion]
  Finite action stationarity is equivalent to both centered field equations.
  \item[Stage1.matched\_free\_histories]
  The Stage-1 prepared reference/body histories satisfy the native recurrence.
  \item[Stage2.free\_family]
  The rotating populated family in Eq.~\eqref{eq:prepared-family} freely evolves
  for admissible data.
  \item[Stage2.full\_first\_variation]
  Native first-order energy equals the C19 clock-curvature source.
  \item[Stage2.clock\_from\_measured\_energy]
  Compactly supported measured energy uniquely determines a bounded decaying
  clock tangent within the family.
  \item[Stage2.weak\_clock\_equation]
  Fixed-scale mesh refinement gives the weak continuum source law.
  \item[Stage2.solid\_ball]
  The continuum Green result holds at every point of a uniform solid ball.
  \item[Stage2.three\_sectors]
  Historical joint package of the ball clock, selected vacuum Maxwell wave,
  and free Dirac bridge.
  \item[NewtonShell.matched\_measured\_mass]
  Every mesh and readout epoch gives the same positive total measured
  first-order energy for the prepared shell and point comparator.
  \item[NewtonShell.shell\_and\_point\_free]
  Both preparations have admissible freely evolving native histories at each
  fixed mesh on an open neighborhood of source strength zero.
  \item[NewtonShell.shell\_integral]
  Rotation-invariant cone-volume weights give the classical reciprocal-distance
  shell integral away from its surface.
  \item[NewtonShell.newton\_shell]
  All interior differential clock readings tend to zero and exterior shell
  readings match the equal-energy point preparation in the limit.
  \item[NewtonShell.uniform\_shell\_clock]
  Uniform finite-spacing clock error on the full region separated from the
  shell surface by a fixed positive margin.
  \item[NewtonShell.radial\_field]
  The limiting potential's radial field is zero inside and inverse-square
  outside, without asserting material acceleration.
\end{description}

Lean 4 provides the proof kernel and elaboration environment~\cite{Lean4};
Mathlib supplies the analysis, topology, measure theory, and algebra used by
the development~\cite{Mathlib2020}. Standard lattice Green-function ideas
provide mathematical context~\cite{LawlerLimic2010}, but the released theorem
statements and their dependencies are checked in Lean.

\section{Red-team assessment}
\label{sec:redteam}

\begin{longtable}{@{}p{0.30\linewidth}p{0.64\linewidth}@{}}
\caption{What the release establishes and what remains open.}\label{tab:claims}\\
\toprule
Category & Assessment \\
\midrule
\endfirsthead
\toprule
Category & Assessment \\
\midrule
\endhead
Action and variation & \textbf{Established.} The complete directed C19 action and both centered Euler rows are machine checked. \\
Prepared weak family & \textbf{Established as existence.} For bounded data and sufficiently small strength, the constructed populations and radii are positive and the histories solve the native equations. \\
Energy source law & \textbf{Established on the family.} The derivative of native two-layer energy sources the C19 fractional clock dent with coefficient $12D$. \\
Continuum limit & \textbf{Established in the stated weak-source order.} Differentiate at zero strength on each mesh, then refine at fixed physical geometry. \\
Uniform spherical shell & \textbf{Established for the prepared weak-source family.} The matched-energy shell and point histories give a nonzero constant cavity deficit and agree outside; uniform error holds away from the surface. The limiting radial derivative is not a force law for material motion. \\
Hard-coded gravity & \textbf{Not inserted as an update.} No Poisson solver or Einstein equation appears in the dynamics. However, the background $A$ is chosen state data and the population is prepared to satisfy the Euler row; generic formation is not proved. \\
Physical clock & \textbf{Open.} $\lVert\chi\rVert/19$ is a declared readout. Its identification with an inhabitant clock requires a same-substrate clock construction. \\
Metric and Einstein equation & \textbf{Open.} Spatial geometry, shift/shear, stress, Einstein tensor, common coupling, and full field-equation closure are absent from Stages 1--2. \\
Newtonian/observational calibration & \textbf{Open.} No SI scale, measured $G$, orbital test, post-Newtonian parameter, lensing, or Shapiro-delay comparison is claimed. \\
Maxwell sector & \textbf{Scoped pass only.} One source-free circular family on a selected axis/frame reaches vacuum Maxwell equations. Sourced and frame-general closure are open. \\
Dirac/electron sector & \textbf{Free-sector bridge only.} The quadratic free Dirac result transfers after full-action equality. A localized physical electron and interactions are open. \\
LeanPool merge & \textbf{Formal integration evidence.} It confirms a checkable Lean contribution, not independent validation of the physical interpretation. \\
\bottomrule
\end{longtable}

The most important possible overstatement would be to call
Eq.~\eqref{eq:continuum-poisson} ``Einstein's equation.'' It is one scalar static
source law. Full weak-field general relativity also requires spatial and
mixed metric information, conservation-compatible stress and momentum, and
agreement among the resulting components. The current result should instead
be read as a necessary intermediate gate whose assumptions are explicit and
machine checkable.

\section{Discussion and next tests}

The formal chain answers a concrete question: can the area-plus-spring action
support an exact weak family whose internally declared clock magnitude has a
native energy source, an inverse-distance tail, and a controlled continuum
limit? Within the stated family, the answer is yes. The proof also shows why
the conclusion is not a numerical artifact: source accounting, uniqueness,
and refinement are theorems rather than regression fits.

The next decisive work is operational rather than cosmetic:
\begin{enumerate}
  \item construct clocks and rulers as freely propagating or bound wave
  configurations and compare their dimensionless readings with
  $\lVert\chi\rVert/19$;
  \item derive spatial response on the same populated family without imposing
  a continuum metric ansatz;
  \item identify momentum and stress from the same native action and energy
  ledger;
  \item test whether the resulting coarse-grained components share one
  coupling and satisfy the static weak-field Einstein equations;
  \item separately test source formation, boundary independence, moving
  probes, radiative modes, and observational calibration.
\end{enumerate}
Failure at any one gate should be reported at that layer, not generalized to
all gravitational behavior. Conversely, the scalar clock result should not
be promoted to later gates before their theorems exist.

\section{Conclusion}

LeanEinsteinDerivation Stage 2 supplies a machine-checked weak-field result
from a specified two-field C19 action. On an explicitly prepared rotating
population, the action's native first-order excess energy uniquely sources a
fractional $\chi$-magnitude clock dent. The discrete C19 Green function and a
fixed-physical-scale refinement yield a continuum Poisson law, a solid-body
solution at all observation points, and an inverse-distance far field.
Version 1.1 adds the uniform shell comparison: independently prepared
positive measured-energy-matched shell and point histories have an equal
limiting exterior clock deficit, while all interior clock-deficit tangents
converge to one nonzero constant. The limiting radial derivative has the
classical shell form with uniformly controlled clock error away from the
surface; material acceleration and calibration remain open.
The original action also admits scoped vacuum Maxwell and free Dirac
sectors with a common native continuum speed, under their own preparations.

This is meaningful progress toward an Einstein derivation, but it is not the
Einstein field equation. The honest endpoint is a formally verified static
clock-source and continuum theorem with explicit preparation assumptions.
The unreleased stages must still convert that readout into operational spatial
geometry and stress-energy closure before an Einstein claim is warranted.

\section*{Data, code, and reproducibility}

The original paper edition remains available at
\href{https://doi.org/10.5281/zenodo.24899715}{doi:10.5281/zenodo.24899715};
the concept DOI is \href{https://doi.org/10.5281/zenodo.24899714}{10.5281/zenodo.24899714}.
The historical source and original LeanPool record are retained in
Section~\ref{sec:repro}. The Version 1.1 shell source is pinned to the owner
\href{https://github.com/gpartin/LeanGravityDerivation/tree/74b436532a45665b8e94b6b01970c58dbea0e308}{LeanGravityDerivation commit \code{74b4365}}
and the accepted
\href{https://github.com/LeanPool/lean-pool/tree/64bba6db5b5be88c4f89539444186f89f236a95a/LeanPool/C19FieldSectors/NewtonShell}{LeanPool shell tree at \code{64bba6d}}.
The owner code retains its MIT license; the nine reviewed shell modules
retain Apache-2.0 notices and full license. This manuscript is licensed
CC BY-NC-ND 4.0, unchanged from Version 1.0. Exact source digests
and dependency revisions are recorded in the owner repository.

\section*{Author and AI-assistance statement}

This is a human-directed research project. AI agents assisted with Lean
coding, testing, source review, and editorial preparation. The author set the
research direction, selected the framework and claims, and personally
inspected and accepted the released source. Machine checking establishes the
formal statements under their hypotheses; it does not replace independent
physical review.

\section*{Acknowledgments}

The author thanks the Lean and Mathlib communities for the theorem-proving
infrastructure, and the LeanPool maintainers for integrating the scoped
Stage-2 theorem.

\end{document}